\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[letterpaper,hmargin=1.05in,vmargin=0.92in]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={The weighted Cheeger constant does not bound the heaviness threshold},pdfauthor={Yan Ru Pei},pdfkeywords={percolation, nonunimodular transitive graphs, heaviness threshold, tiltability threshold, weighted Cheeger constant, weighted amenability}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\dV}{\partial_V}
\newcommand{\Phw}{\Phi^{w}_V}
\newcommand{\Pht}[1]{\Phi^{(#1)}_V}
\newcommand{\ph}{p_h}
\newcommand{\pt}{p_t}
\newcommand{\Trs}{T_{r,s}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{The weighted Cheeger constant does not bound\\the heaviness threshold}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 9, 2026}
\begin{document}
\maketitle
\begin{abstract}
Terlov and Tim\'ar asked whether the Benjamini--Schramm inequality \(p_c\le 1/(\Phi_V+1)\) has the weighted analogue \(\ph(G,\Gamma)\le 1/(\Phw(G)+1)\) for a closed transitive group \(\Gamma\) of automorphisms with relative weight function \(w\), where \(\ph\) is the heaviness threshold and \(\Phw\) the weighted vertex Cheeger constant. We show that it does not. On their oriented trees \(\Trs\), in which every vertex has \(r\) parents and \(s\) children, we compute \(\Phw(\Trs)=(r-1)(r+s)/r\) and show that \(\ph(\Trs)\ge 1/\rho_{r,s}\) with \(\rho_{r,s}=\sqrt{rs}+\sqrt{(r-1)(s-1)}\). The inequality therefore fails on \(T_{2,14}\), \(T_{3,11}\) and \(T_{2,100}\), and along \(T_{2,s}\) the product \(\ph\cdot(\Phw+1)\) grows at least like \(\sqrt s\), so no constant factor repairs it; neither does replacing \(w\) by another power \(w^\theta\). What survives is a bound for Hutchcroft's tilted critical points: the Benjamini--Schramm exploration, run in expectation with the weights \(w^\theta\), gives \(p_c(\theta)\le 1/(\Pht{\theta}+1)\) for every real \(\theta\), where \(\Pht{\theta}\) is the Cheeger constant for the weights \(w^\theta\). For the tiltability threshold this reads \(\pt\le 1/(\Pht{1/2}+1)\), with equality on regular trees and on the trees \(T_{1,s}\).
\end{abstract}

\section{Introduction}\label{sec:intro}

Let \(G=(V,E)\) be an infinite, connected, locally finite graph and \(\Gamma\subseteq\operatorname{Aut}(G)\) a closed subgroup acting transitively on \(V\). Benjamini and Schramm \cite[Theorem~2]{BS96} proved \(p_c(G)\le 1/(\Phi_V(G)+1)\), where \(\Phi_V(G)=\inf_F|\dV F|/|F|\) over finite nonempty \(F\subseteq V\) and \(\dV F\) is the external vertex boundary. When \(\Gamma\) is nonunimodular, its relative weight function \(w\) (Section~\ref{sec:setting}) splits infinite clusters into light ones, of finite total weight, and heavy ones, and the heaviness threshold \(\ph(G,\Gamma)\) is the point above which heavy clusters exist \cite{HPS99,Hut20}. With the weighted Cheeger constant \(\Phw(G)=\inf_F w(\dV F)/w(F)\) of \cite{BLPS99}, Terlov and Tim\'ar prove \(\ph^{\mathrm{bond}}\le\ph^{\mathrm{site}}\le d/(\Phw+d)\) for \(G\) of degree \(d\) \cite[Theorem~2.18, Lemma~7.2 and (25)]{TT25}, and ask \cite[Question~7.1]{TT25} whether
\begin{equation}\label{eq:question}
\ph(G,\Gamma)\le\frac{1}{\Phw(G)+1}.
\end{equation}
Their \(\ph\) refers to bond percolation \cite[\S1.1]{TT25}, the strongest reading by \cite[Lemma~7.2]{TT25}.

The answer is negative already on the trees of \cite[Example~2.7]{TT25}. For integers \(1\le r<s\), \(\Trs\) is the \((r+s)\)-regular tree with its edges oriented so that every vertex has \(r\) outgoing edges, to its \emph{parents}, and \(s\) incoming edges, from its \emph{children}, and \(\Gamma\) is the group of orientation-preserving automorphisms. Put \(\rho_{r,s}:=\sqrt{rs}+\sqrt{(r-1)(s-1)}\).

\begin{theorem}\label{thm:main}
Let \(2\le r<s\). Then \(\Phw(\Trs)=(r-1)(r+s)/r\) and
\[
\ph^{\mathrm{site}}(\Trs)\ \ge\ \ph^{\mathrm{bond}}(\Trs)\ \ge\ \pt(\Trs)\ =\ 1/\rho_{r,s}.
\]
Consequently \eqref{eq:question} fails, for bond and for site percolation, whenever \(\rho_{r,s}<r+s-s/r\); in particular it fails on \(T_{2,14}\), \(T_{3,11}\) and \(T_{2,100}\) (Table~\ref{tab:values}). Moreover
\[
\ph(\Trs)\bigl(\Phw(\Trs)+1\bigr)\ \ge\ \frac{(r-1)\sqrt s}{r\bigl(\sqrt r+\sqrt{r-1}\bigr)}\ \xrightarrow[s\to\infty]{}\ \infty .
\]
\end{theorem}

Here \(\pt\) is Hutchcroft's tiltability threshold (Section~\ref{sec:setting}). On \(\Trs\), \(\Phw\approx(r-1)s/r\) is dominated by the heavy parents on the boundary of a set. Heuristically, near \(p=1/\rho_{r,s}\) a cluster gains weight mainly by climbing, which offers only \(r\) choices per step, and what matters is the growth rate \(\rho_{r,s}\approx(\sqrt r+\sqrt{r-1})\sqrt s\) of the \(\sqrt w\)-tilted spheres.

No other power of \(w\) repairs \eqref{eq:question}. For \(\theta\in\R\) let \(\Pht{\theta}(G):=\inf_F w^\theta(\dV F)/w^\theta(F)\) over finite nonempty \(F\), where \(w^\theta(A):=\sum_{x\in A}w(x)^\theta\); thus \(\Pht{0}=\Phi_V\) and \(\Pht{1}=\Phw\).

\begin{proposition}\label{prop:notheta}
For every \(\theta\in\R\) and \(C<\infty\) there is a pair \((G,\Gamma)\) as above with \(\ph(G,\Gamma)>C/(\Pht{\theta}(G)+1)\): for \(\theta=1\) the tree \(T_{2,s}\) with \(s\) large, and for \(\theta\ne1\) the tree \(T_{1,s}\) with \(s\) large, on which \(\ph=1\) and \(\Pht{\theta}=s^{|1-\theta|}-1\).
\end{proposition}

What holds is the Benjamini--Schramm bound for the tilted critical points of Hutchcroft \cite{Hut20}: \(p_c(\theta)\) is the supremum of those \(p\) at which the expected \(w^\theta\)-weight of the cluster of a vertex is finite, and \(\pt=p_c(1/2)\le\ph\).

\begin{theorem}\label{thm:pt}
For every \((G,\Gamma)\) as above and every \(\theta\in\R\),
\[
p_c(\theta)\le\frac{1}{\Pht{\theta}(G)+1};\qquad\text{in particular}\qquad \pt(G,\Gamma)\le\frac{1}{\Pht{1/2}(G)+1}.
\]
The second bound is an equality on the regular trees with their full automorphism groups and on the trees \(T_{1,s}\), and it is strict on \(\Trs\) for \(2\le r<s\).
\end{theorem}

So the bound holds one threshold below \(\ph\) and, by Theorem~\ref{thm:main} and Proposition~\ref{prop:notheta}, cannot be moved up to \(\ph\) with any exponent. The proof runs the exploration of Benjamini and Schramm \cite{BS96}, in the edge form of \cite[proof of Theorem~6.46]{LP16}, in expectation and with the weights \(w^\theta\) of the revealed vertices. Their law-of-large-numbers step has no weighted analogue, since one revealed vertex can outweigh all earlier ones; Theorem~\ref{thm:main} shows that this loss is real. The question and the trees \(\Trs\) are due to Terlov and Tim\'ar \cite{TT25}, and the exploration argument to Benjamini and Schramm \cite{BS96}; \(\ph\), \(p_c(\theta)\) and \(\pt\) are as defined by Hutchcroft \cite{Hut20}. An ancillary script checks Table~\ref{tab:values} in exact arithmetic and tests Lemmas~\ref{lem:trs} and~\ref{lem:t1s} on all small subsets of balls.

\section{Setting}\label{sec:setting}

\paragraph{Weights.} For \(x,y\in V\) let \(w_y(x):=|\Gamma_x y|/|\Gamma_y x|\) \cite[(1)]{TT25}, where \(\Gamma_v\) is the stabilizer of \(v\) and \(\Gamma_v u\) the orbit of \(u\) under it. Fix a reference vertex \(o\) and write \(w(x):=w_o(x)\), which is \(\Delta(o,x)\) in the notation of \cite{Hut20}. We use the cocycle identity \(w_o(x)\,w_x(y)=w_o(y)\) \cite[Lemma~2.3]{Hut20} and the invariance \(w_{\gamma y}(\gamma x)=w_y(x)\), \(\gamma\in\Gamma\). A set \(A\subseteq V\) is \emph{heavy} if \(w(A)=\infty\) and \emph{light} otherwise; by the cocycle identity, neither this nor \(\Pht{\theta}(G)\) depends on \(o\).

\paragraph{Percolation.} Let \(\PP_p\) be Bernoulli(\(p\)) bond percolation on \(G\), \(K_v\) the open cluster of \(v\), and \(\tau_p(u,v)=\PP_p(u\leftrightarrow v)\). Following \cite[\S\S1.1, 1.3]{Hut20},
\begin{gather*}
\ph(G,\Gamma):=\inf\{p\in[0,1]:\ \text{there is a heavy cluster } \PP_p\text{-a.s.}\},\\
X_{p,\theta}:=\E_p\,w^\theta(K_o)=\textstyle\sum_{x\in V}\tau_p(o,x)\,w(x)^\theta,\qquad p_c(\theta):=\sup\{p:\ X_{p,\theta}<\infty\},\\
\pt(G,\Gamma):=\sup\{p:\ X_{p,\theta}<\infty\ \text{for some }\theta\in\R\}.
\end{gather*}
Hutchcroft writes \(\lambda\) for our \(\theta\). For nonunimodular \(\Gamma\) he shows \(X_{p,\theta}=X_{p,1-\theta}\) and \(\pt=p_c(1/2)\) \cite[(3.1) and \S3]{Hut20}; for unimodular \(\Gamma\), \(w\equiv1\) and both are trivial. Also \(p_c(0)=p_c(1)=p_c\le\pt\le\ph\) \cite[\S1.3]{Hut20}. This \(\ph\) is the heaviness threshold of \cite[\S1.1 and Figure~1]{TT25}. The site thresholds \(\ph^{\mathrm{site}}\) and \(p_c^{\mathrm{site}}(\theta)\) are defined in the same way with Bernoulli site percolation.

\paragraph{The trees.} On \(\Trs\) let \(h\colon V\to\mathbb Z\) be the height, with \(h(o)=0\) and \(h\) increasing by one from a child to a parent, and put \(q:=s/r\). If \(y\) is a parent of \(x\), then \(\Gamma_y\) permutes the \(s\) children of \(y\) transitively and \(\Gamma_x\) the \(r\) parents of \(x\), so \(w_x(y)=s/r\) \cite[Example~2.7]{TT25} and \(w(x)=q^{h(x)}\). Every vertex \(x\) has \(r\) parents of weight \(q\,w(x)\) and \(s\) children of weight \(w(x)/q\), and \(\sum_{y\sim x}w(y)=(r+s)w(x)\), as in \cite[Lemma~2.14]{TT25}. The tree \(T_{1,s}\) is the \((s+1)\)-regular tree with the group fixing an end, the first example of \cite[\S8.1]{Hut20}. For \(v\in V\) and \(n\ge0\) the \emph{down-cone} \(K_n(v)\) consists of \(v\) and the vertices reached from \(v\) by at most \(n\) steps from a parent to a child; its level \(j\) has \(s^j\) vertices of weight \(w(v)q^{-j}\).

\section{Cheeger constants of the trees}\label{sec:cheeger}

\begin{lemma}\label{lem:trs}
Let \(1\le r<s\) and \(\theta\ge0\) with \(a:=q^\theta\le s\). Put \(\mu:=w^\theta\) and \(\varphi_\theta:=(r-1)a+s/a-1\). Every finite nonempty \(F\subseteq V(\Trs)\) satisfies
\begin{equation}\label{eq:lower}
\mu(\dV F)\ \ge\ \varphi_\theta\,\mu(F)+\sum_{C}\max_C\mu,
\end{equation}
the sum over the connected components \(C\) of \(F\), and every down-cone satisfies \(\mu(\dV K_n(v))=\varphi_\theta\,\mu(K_n(v))+(1+a)\,\mu(v)\). Hence \(\Pht{\theta}(\Trs)=\varphi_\theta\), and the infimum is not attained. In particular
\begin{equation}\label{eq:values}
\Phw(\Trs)=\frac{(r-1)(r+s)}{r},\qquad \Pht{1/2}(\Trs)=2\sqrt{rs}-\sqrt{s/r}-1.
\end{equation}
\end{lemma}

\begin{proof}
Each vertex \(x\) has \(r\) parents with \(\mu=a\,\mu(x)\) and \(s\) children with \(\mu=\mu(x)/a\), so \(\sum_{y\sim x}\mu(y)=(ra+s/a)\,\mu(x)\). For an edge \(e\) let \(\ell(e)\) be its lower endpoint, the child; the two endpoints of \(e\) carry \((1+a)\,\mu(\ell(e))\) together.

\emph{Connected sets.} Let \(C\) be finite, nonempty and connected. Since \(\Trs\) is a tree, every vertex of \(\dV C\) has exactly one neighbour in \(C\). Summing \(\sum_{y\sim x}\mu(y)\) over \(x\in C\) therefore counts every vertex of \(\dV C\) once and both endpoints of every edge of \(C\) once:
\begin{equation}\label{eq:count}
(ra+s/a)\,\mu(C)=\mu(\dV C)+(1+a)\sum_{e\in E(C)}\mu(\ell(e)).
\end{equation}
Let \(M_C:=\mu(x_C)\) with \(x_C\) a vertex of \(C\) at which \(\mu\) is maximal. Sending each edge of \(C\) to its endpoint farther from \(x_C\) is a bijection \(E(C)\to C\setminus\{x_C\}\), and since \(a\ge1\), \(\ell(e)\) is the lighter endpoint of \(e\). So \(\sum_{e}\mu(\ell(e))\le\mu(C)-M_C\), and \eqref{eq:count} gives
\begin{equation}\label{eq:conn}
\mu(\dV C)\ \ge\ (ra+s/a-1-a)\,\mu(C)+(1+a)M_C=\varphi_\theta\,\mu(C)+(1+a)M_C .
\end{equation}

\emph{General sets.} Let \(F\) have components \(C_1,\dots,C_m\). A vertex of \(F\) adjacent to \(C_i\) lies in \(C_i\), so \(\dV C_i\cap F=\emptyset\) and \(\dV F=\bigcup_i\dV C_i\). For \(z\in\dV F\) let \(k(z)\) be the number of \(i\) with \(z\in\dV C_i\); then
\begin{equation}\label{eq:incl}
\mu(\dV F)=\sum_i\mu(\dV C_i)-\sum_{z\in\dV F}\bigl(k(z)-1\bigr)\mu(z).
\end{equation}
Let \(Z:=\{z:k(z)\ge2\}\) and let \(B\) be the bipartite graph on \(\{C_1,\dots,C_m\}\cup Z\) with \(C_i\sim z\) if and only if \(z\in\dV C_i\). As a vertex has at most one neighbour in each \(C_i\), \(B\) is a subgraph of the forest obtained by contracting each \(C_i\) in the forest that \(\Trs\) induces on \(F\cup Z\); so \(B\) is a forest. Root each component of \(B\) at one of the \(C_i\). Then each \(z\in Z\) has one parent and \(k(z)-1\) children, and each non-root \(C_i\) has one parent \(z(C_i)\), which is adjacent to a vertex of \(C_i\); as adjacent vertices differ in \(\mu\) by a factor at most \(a\),
\[
\sum_{z}\bigl(k(z)-1\bigr)\mu(z)=\sum_{C_i\text{ not a root}}\mu\bigl(z(C_i)\bigr)\le a\sum_i M_{C_i}.
\]
With \eqref{eq:conn} and \eqref{eq:incl} this gives \(\mu(\dV F)\ge\varphi_\theta\mu(F)+\sum_i(1+a-a)M_{C_i}\), which is \eqref{eq:lower}.

\emph{Down-cones.} Let \(K=K_n(v)\) and \(b:=s/a\ge1\). The boundary of \(K\) consists of the \(r\) parents of \(v\), the \(r-1\) parents outside \(K\) of each vertex at levels \(1,\dots,n\), and the \(s\) children of each vertex at level \(n\); these are distinct, since a vertex outside the connected set \(K\) has at most one neighbour in \(K\). Level \(j\) has \(s^j\) vertices with \(\mu=\mu(v)a^{-j}\), so with \(W_n:=\sum_{j=0}^n b^j=\mu(K)/\mu(v)\) and \(b^{n+1}=1+(b-1)W_n\),
\[
\mu(\dV K)/\mu(v)=ra+(r-1)a\textstyle\sum_{j=1}^n b^j+b^{n+1}=\varphi_\theta W_n+1+a .
\]
Since \(b\ge1\), \(W_n\to\infty\) and \(\mu(\dV K_n(v))/\mu(K_n(v))\to\varphi_\theta\). With \eqref{eq:lower} this proves \(\Pht{\theta}(\Trs)=\varphi_\theta\), not attained. For \eqref{eq:values} take \(a=q\) and \(a=\sqrt q\).
\end{proof}

\begin{lemma}\label{lem:t1s}
Let \(s\ge2\) and \(\theta\in\R\). Then \(\Pht{\theta}(T_{1,s})=s^{|1-\theta|}-1\), which is positive for \(\theta\ne1\).
\end{lemma}

\begin{proof}
Put \(\mu:=w^\theta\). In \(T_{1,s}\) every vertex has a single parent, of \(\mu\)-weight \(s^\theta\mu(x)\), and \(s\) children, of \(\mu\)-weight \(s^{-\theta}\mu(x)\).

\emph{Lower bound for \(\theta<1\).} In \(T_{1,s}\) the path between two vertices climbs from each to their nearest common ancestor. So a finite connected \(C\) has a unique highest vertex \(t_C\), and every other vertex of \(C\) has its parent in \(C\), because its path to \(t_C\) lies in \(C\) and climbs to a common ancestor no higher than \(t_C\). Thus \(\dV C\) consists of the parent of \(t_C\) and the children of vertices of \(C\) that are not in \(C\), and \(C\setminus\{t_C\}\) consists of children of vertices of \(C\). Hence
\[
\mu(\dV C)=s^\theta\mu(t_C)+s^{1-\theta}\mu(C)-\bigl(\mu(C)-\mu(t_C)\bigr)=(s^{1-\theta}-1)\,\mu(C)+(1+s^\theta)\,\mu(t_C).
\]
For general \(F\) with components \(C_i\), use \eqref{eq:incl}. The \(F\)-neighbours of \(z\in\dV F\) lie in distinct components; at most one of them is the parent of \(z\), and the others are children of \(z\) whose parent is not in \(F\), that is, tops \(t_{C_i}\). So \(k(z)-1\) is at most the number of \(i\) for which \(z\) is the parent of \(t_{C_i}\), and
\[
\mu(\dV F)\ \ge\ \textstyle\sum_i\bigl((s^{1-\theta}-1)\mu(C_i)+(1+s^\theta)\mu(t_{C_i})\bigr)-s^\theta\sum_i\mu(t_{C_i})\ >\ (s^{1-\theta}-1)\,\mu(F).
\]

\emph{Lower bound for \(\theta>1\).} Put \(\alpha:=s^{1-\theta}<1\). For \(x\in F\) the first vertex \(A(x)\notin F\) on the ray of ancestors of \(x\) exists, as \(F\) is finite, and lies in \(\dV F\). Since \(x\) is a strict descendant of \(A(x)\), and the strict descendants of \(z\) have mass \(\sum_{j\ge1}s^j s^{-\theta j}\mu(z)=\mu(z)\,\alpha/(1-\alpha)\), we get \(\mu(F)\le\mu(\dV F)\,\alpha/(1-\alpha)\), that is, \(\mu(\dV F)/\mu(F)\ge s^{\theta-1}-1\).

\emph{Upper bounds.} For \(\theta\le1\) use the down-cones of Lemma~\ref{lem:trs} with \(r=1\), \(a=s^\theta\) (the identity holds for every \(a>0\), and \(W_n\to\infty\) as \(b=s^{1-\theta}\ge1\)). For \(\theta>1\), \(F_n:=K_n(v)\setminus\{v\}\) has boundary \(\{v\}\) plus the children of level \(n\), so \(\mu(\dV F_n)/\mu(F_n)=(1+\alpha^{n+1})/\sum_{j=1}^n\alpha^j\to s^{\theta-1}-1\).
\end{proof}

\section{The counterexample}\label{sec:counter}

\begin{proposition}\label{prop:pt-trs}
Let \(1\le r<s\). Then \(p_c(1/2)=\pt(\Trs)=1/\rho_{r,s}\). For \(p<1/\rho_{r,s}\), almost surely all clusters of Bernoulli(\(p\)) bond percolation and of Bernoulli(\(p\)) site percolation on \(\Trs\) are light. Hence \(\ph^{\mathrm{bond}}(\Trs)\ge1/\rho_{r,s}\) and \(\ph^{\mathrm{site}}(\Trs)\ge1/\rho_{r,s}\).
\end{proposition}

\begin{proof}
On a tree \(\tau_p(o,x)=p^{|x|}\), where \(|x|\) is the graph distance, so \(X_{p,1/2}=\sum_{n\ge0}p^nS_n\) with \(S_n:=\sum_{|x|=n}w(x)^{1/2}\). For \(n\ge1\) write \(S_n=U_n+D_n\) according to whether the path from \(o\) to \(x\) ends with a step up, to a parent, or down, to a child. A vertex at distance \(n\) reached by a step up has as neighbours at distance \(n+1\) its \(r\) parents and \(s-1\) of its children; one reached by a step down has \(r-1\) of its parents and its \(s\) children. A step up multiplies \(w^{1/2}\) by \(\sqrt q\), a step down by \(1/\sqrt q\). Hence \((U_{n+1},D_{n+1})^{\mathsf T}=M(\sqrt q)\,(U_n,D_n)^{\mathsf T}\), with \(U_1=r\sqrt q\), \(D_1=s/\sqrt q\) and
\begin{equation}\label{eq:matrix}
M(t):=\begin{pmatrix} rt & (r-1)t\\ (s-1)/t & s/t\end{pmatrix},\qquad \operatorname{tr}M(t)=rt+\frac st,\qquad \det M(t)=r+s-1 .
\end{equation}
At \(t=\sqrt q\) the trace is \(2\sqrt{rs}\), so the eigenvalues are \(\sqrt{rs}\pm\sqrt{(r-1)(s-1)}\) and the spectral radius is \(\rho_{r,s}\). If \(r\ge2\), \(M(\sqrt q)\) and \((U_1,D_1)\) are entrywise positive, and the Perron--Frobenius theorem gives \(c\rho_{r,s}^n\le S_n\le C\rho_{r,s}^n\) with \(0<c\le C\). If \(r=1\), \(M(\sqrt s)=\sqrt s\bigl(\begin{smallmatrix}1&0\\(s-1)/s&1\end{smallmatrix}\bigr)\) and \(S_n=s^{n/2}\bigl(2+(n-1)(s-1)/s\bigr)\). In both cases \(X_{p,1/2}<\infty\) if and only if \(p\rho_{r,s}<1\), so \(p_c(1/2)=1/\rho_{r,s}\), and \(\pt=p_c(1/2)\) \cite[\S3]{Hut20}. (With \(t=q^\theta\) the recursion gives \(p_c(\theta)=1/\varrho(M(q^\theta))\), \(\varrho\) the spectral radius; as \(\det M(t)=r+s-1\) is constant, the eigenvalues are real (\((\operatorname{tr}M(t))^2\ge4rs\ge4(r+s-1)\)), so \(\varrho\) increases with the trace, which is minimal at \(t=\sqrt{s/r}\); the \(\sqrt w\) tilt is the best one, as \(\pt=p_c(1/2)\) predicts.)

Let \(p<1/\rho_{r,s}\). Then \(w^{1/2}(K_o)<\infty\) a.s., so \(w(K_o)\le\bigl(w^{1/2}(K_o)\bigr)^2<\infty\) a.s. For \(v\in V\) choose \(\gamma\in\Gamma\) with \(\gamma o=v\). The law of percolation is \(\Gamma\)-invariant and \(w_{\gamma o}(\gamma x)=w_o(x)\), so \(w_v(K_v)\) has the law of \(w_o(K_o)\), and \(w(K_v)=w_o(v)\,w_v(K_v)\). So each \(K_v\) is light a.s., and since \(V\) is countable there is a.s.\ no heavy cluster. For site percolation on a tree, given that \(o\) is open, the site cluster of \(o\) has the law of the bond cluster (declare the edge from \(x\ne o\) towards \(o\) open if and only if \(x\) is open), and the same argument applies. Hence \(p\le\ph\) in both cases; for bond percolation this is the inequality \(\pt\le\ph\) of \cite[\S1.3]{Hut20}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemma~\ref{lem:trs}, \(c:=\Phw(\Trs)=(r-1)(r+s)/r\), so \(c+1=r+s-s/r\). By Proposition~\ref{prop:pt-trs}, \(\ph^{\mathrm{bond}}\ge\pt=1/\rho_{r,s}\), and \(\ph^{\mathrm{site}}\ge\ph^{\mathrm{bond}}\) by \cite[Lemma~7.2]{TT25}. If \(\rho_{r,s}<c+1\), then \(\ph\ge1/\rho_{r,s}>1/(c+1)\), and \eqref{eq:question} fails. For \(T_{2,14}\), \(c+1=9\), and \(\sqrt{28}+\sqrt{13}<9\) is equivalent to \(13<81-18\sqrt{28}+28\), that is, \(18\sqrt{28}<96\), or \(9072<9216\). Finally \(c+1\ge(r-1)s/r\) and \(\rho_{r,s}\le\sqrt s\,(\sqrt r+\sqrt{r-1})\), so \(\ph(c+1)\ge(c+1)/\rho_{r,s}\ge(r-1)\sqrt s/\bigl(r(\sqrt r+\sqrt{r-1})\bigr)\).
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{lcccc}
\toprule
tree & \(\Phw\) & \(1/\rho_{r,s}\le\ph\) & \(1/(\Phw+1)\) & violation certified\\
\midrule
\(T_{2,13}\) & \(15/2\) & \(0.116780\) & \(0.117647\) & no\\
\(T_{2,14}\) & \(8\) & \(0.112397\) & \(0.111111\) & yes\\
\(T_{3,10}\) & \(26/3\) & \(0.102882\) & \(0.103448\) & no\\
\(T_{3,11}\) & \(28/3\) & \(0.097879\) & \(0.096774\) & yes\\
\(T_{2,100}\) & \(51\) & \(0.041508\) & \(0.019231\) & yes\\
\bottomrule
\end{tabular}
\caption{\(1/\rho_{r,s}\le\ph(\Trs)\) against the right side of \eqref{eq:question}. ``Yes'' means \(\rho_{r,s}<\Phw+1\), decided exactly (\(\sqrt a+\sqrt b<R\) iff \(R^2>a\), \(R^2+a-b>0\), \((R^2+a-b)^2>4R^2a\)); ``no'' means only that the lower bound certifies no violation.}
\label{tab:values}
\end{table}

For \(r=2\) the first case certified by the lower bound is \(s=14\), and for \(r=3,4,5\) it is \(s=11\). Along \(T_{2,s}\) the ratio \((\Phw+1)/\rho_{2,s}\) is \(1.0116\), \(2.158\), \(20.72\) and \(207.1\) at \(s=14,10^2,10^4,10^6\), growing like \(\sqrt s/(2(1+\sqrt2))\). For comparison, \cite[(25)]{TT25} gives \(\ph(\Trs)\le r/(2r-1)\). The edge form of \eqref{eq:question} fails too: the edge constant \(\iota^w_E\) of \cite[(7)]{TT25} charges \(F\) with \(\sum w(x)\) over the edges \(xz\), \(x\in F\not\ni z\); on \(\Trs\) this is additive over components and equals \(w(\dV F)\) for connected \(F\), by the count behind \eqref{eq:count}, so \(\iota^w_E(\Trs)=\Phw(\Trs)\).

\begin{remark}[\(\ph\) on \(\Trs\)]\label{rem:ph-pt}
For \(r\ge2\) we expect \(\ph(\Trs)=\pt(\Trs)=1/\rho_{r,s}\), as for the tree of \cite[Proposition~8.1]{Hut20}; for \(r=1\), \(\ph=1>\pt\). For \(p>1/\rho_{r,s}\) the cluster of \(o\) is a two-type branching random walk on heights whose matrix of Laplace transforms \(p\,M(e^t)\) has spectral radius above one for every \(t\), and maximal-displacement results going back to Biggins \cite{Big77} should give, with positive probability, a cluster of unbounded height, hence heavy. We have not carried this out; nothing here depends on it.
\end{remark}

\begin{proof}[Proof of Proposition~\ref{prop:notheta}]
For \(\theta=1\) take \(T_{2,s}\): by Theorem~\ref{thm:main}, \(\ph(\Phw+1)\ge\sqrt s/(2(\sqrt2+1))\to\infty\). For \(\theta\ne1\) take \(T_{1,s}\), where \(\Pht{\theta}+1=s^{|1-\theta|}\to\infty\) by Lemma~\ref{lem:t1s}. It remains to show \(\ph^{\mathrm{bond}}(T_{1,s})=1\), which also follows from \cite[Corollary~6.3]{TT25}, as \(T_{1,s}\) is \(w\)-amenable (Lemma~\ref{lem:t1s} with \(\theta=1\)) and \(p_u=1\) on a tree, and gives \(\ph^{\mathrm{site}}=1\) by \cite[Lemma~7.2]{TT25}. Fix \(p<1\) and let \(o=a_0,a_1,\dots\) be the ancestors of \(o\), with \(a_{k+1}\) the parent of \(a_k\). Let \(D_k\) be the set of vertices joined to \(a_k\) by an open path in the down-cone of \(a_k\). Level \(j\) of that cone has \(s^j\) vertices of weight \(w(a_k)s^{-j}\), each in \(D_k\) with probability \(p^j\), so \(\E_p w(D_k)=w(a_k)/(1-p)<\infty\) and all \(D_k\) are light a.s. Almost surely some edge \(a_ka_{k+1}\) is closed; for the least such \(k\), \(K_o=D_k\), because the down-cone of \(a_k\) is joined to the rest of the tree only through that edge. So \(K_o\) is light a.s., and by invariance and countability, as in the proof of Proposition~\ref{prop:pt-trs}, all clusters are light a.s.
\end{proof}

\section{The tiltability threshold}\label{sec:pt}

\begin{proposition}\label{prop:wald}
Let \(G=(V,E)\) be an infinite, connected, locally finite graph, \(o\in V\), \(\mu\colon V\to(0,\infty)\), and \(\Phi_\mu:=\inf_F\mu(\dV F)/\mu(F)\) over finite nonempty \(F\subseteq V\). For Bernoulli(\(p\)) bond percolation with \(0\le p<1\) and \(X:=\E_p\mu(K_o)\in[\mu(o),\infty]\),
\begin{equation}\label{eq:wald}
(1-p)\bigl(X-\mu(o)\bigr)\ \ge\ p\,\E_p\,\mu(\dV K_o),
\end{equation}
and \(\E_p\,\mu(\dV K_o)\ge\Phi_\mu X\) if \(X<\infty\). Consequently, if \(\Phi_\mu>0\) and \(X<\infty\), then \(p<1/(1+\Phi_\mu)\) and \(X\ge(1-p)\mu(o)/\bigl(1-p(1+\Phi_\mu)\bigr)\).
\end{proposition}

\begin{proof}
\emph{Exploration.} Fix an enumeration \(e^1,e^2,\dots\) of \(E\) and let \(C_0:=\{o\}\). At step \(k\ge1\), if some unrevealed edge has exactly one endpoint in \(C_{k-1}\), let \(e_k\) be the one of least index and \(y_k\) its endpoint outside \(C_{k-1}\); reveal the state of \(e_k\), and set \(C_k:=C_{k-1}\cup\{y_k\}\) if \(e_k\) is open and \(C_k:=C_{k-1}\) otherwise. If there is no such edge, stop; let \(T\le\infty\) be the number of steps. This is the exploration of \cite[proof of Theorem~6.46]{LP16}.

\emph{Fairness.} Let \(C_\infty:=\bigcup_kC_k\), and let \(e=e^i\) have exactly one endpoint in \(C_\infty\), lying in \(C_j\). After step \(j\), while \(e\) is unrevealed it is a candidate, so each revealed edge has index at most \(i\), and \(e\) is revealed within \(i\) further steps. Hence \(C_\infty=K_o\), since an open path from \(o\) leaving \(C_\infty\) would contain such an edge, revealed and open; and every edge with exactly one endpoint in \(K_o\) is revealed, closed, and has its endpoint outside \(K_o\) as its \(y_k\).

\emph{Accounting.} Each vertex of \(K_o\setminus\{o\}\) is \(y_k\) for exactly one open \(e_k\), and each open \(e_k\) adds its \(y_k\), so \(\sum_{k\le T,\,e_k\text{ open}}\mu(y_k)=\mu(K_o)-\mu(o)\). By fairness each \(z\in\dV K_o\) is \(y_k\) for some closed \(e_k\), so \(\sum_{k\le T,\,e_k\text{ closed}}\mu(y_k)\ge\mu(\dV K_o)\).

\emph{Expectations.} Let \(\mathcal F_{k}\) be generated by the states of \(e_1,\dots,e_{k}\). The event \(\{T\ge k\}\) and \(e_k\), \(y_k\) are \(\mathcal F_{k-1}\)-measurable, and on \(\{T\ge k\}\) the state of \(e_k\) is independent of \(\mathcal F_{k-1}\) and open with probability \(p\), as \(e_k\notin\{e_1,\dots,e_{k-1}\}\). So \(m_k:=\mu(y_k)\mathbf 1\{T\ge k\}\ge0\) satisfies \(\E[m_k\mathbf 1\{e_k\text{ open}\}]=p\,\E m_k\) and \(\E[m_k\mathbf 1\{e_k\text{ closed}\}]=(1-p)\E m_k\) in \([0,\infty]\). Summing over \(k\) by monotone convergence and using the accounting, \(X-\mu(o)=p\sum_k\E m_k\) and \((1-p)\sum_k\E m_k\ge\E\,\mu(\dV K_o)\), which give \eqref{eq:wald}.

\emph{Infinite clusters.} If \(A\subseteq V\) is nonempty with \(\mu(A)<\infty\), then \(\mu(\dV A)\ge\Phi_\mu\mu(A)\): for \(A_n:=A\cap B_n(o)\ne\emptyset\), with \(B_n(o)\) the ball of radius \(n\), we have \(\dV A_n\subseteq\dV A\cup(A\setminus A_n)\), so \(\Phi_\mu\mu(A_n)\le\mu(\dV A)+\mu(A\setminus A_n)\); let \(n\to\infty\). If \(X<\infty\), then \(\mu(K_o)<\infty\) a.s., so \(\E\mu(\dV K_o)\ge\Phi_\mu X\), and with \eqref{eq:wald}, \(\bigl(1-p(1+\Phi_\mu)\bigr)X\ge(1-p)\mu(o)>0\).
\end{proof}

\begin{corollary}\label{cor:pt}
Let \((G,\Gamma)\) be as in Section~\ref{sec:intro} and \(\theta\in\R\). Then \(p_c(\theta)\le1/(\Pht{\theta}(G)+1)\); in particular \(\pt(G,\Gamma)\le1/(\Pht{1/2}(G)+1)\).
\end{corollary}

\begin{proof}
If \(\Pht{\theta}(G)=0\) there is nothing to prove. Otherwise apply Proposition~\ref{prop:wald} with \(\mu=w^\theta\), so that \(\mu(o)=1\) and \(\Phi_\mu=\Pht{\theta}(G)\); at \(p=1\), \(X=\mu(V)=\infty\), since otherwise the balls \(B_n(o)\) would give \(\Phi_\mu=0\). The bound on \(\pt\) follows from \(\pt=p_c(1/2)\) (Section~\ref{sec:setting}).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pt}]
The inequalities are Corollary~\ref{cor:pt}. On the \(d\)-regular tree with its full automorphism group \(w\equiv1\), so \(\Pht{1/2}=\Phi_V=d-2\) (Lemma~\ref{lem:trs} with \(\theta=0\), applied to \(T_{1,d-1}\), whose underlying graph is the \(d\)-regular tree, \(d\ge3\)) and \(\pt=p_c=1/(d-1)\). On \(T_{1,s}\), \(\pt=1/\sqrt s\) and \(\Pht{1/2}=\sqrt s-1\) by Proposition~\ref{prop:pt-trs} and Lemma~\ref{lem:t1s}. On \(\Trs\), \(\pt=1/\rho_{r,s}\) and \(\Pht{1/2}+1=\sqrt{rs}+(r-1)\sqrt{s/r}\) by \eqref{eq:values}, which is below \(\rho_{r,s}\) if and only if \((r-1)^2s/r<(r-1)(s-1)\), that is, \(2\le r<s\).
\end{proof}

\begin{remark}\label{rem:pt}
(a) \emph{Site percolation.} The vertex exploration of \cite{BS96} gives the same bound for \(p_c^{\mathrm{site}}(\theta)\); the proof is that of Proposition~\ref{prop:wald} with vertices revealed in place of edges. This implies the bond bound, since in Hammersley's coupling \cite{Ham61}, as in the proof of \cite[Proposition~7.10]{LP16}, the site cluster of an open vertex lies in its bond cluster, so \(p_c^{\mathrm{bond}}(\theta)\le p_c^{\mathrm{site}}(\theta)\); the edge exploration avoids this step.

(b) \emph{\(\theta=0\).} With \(\mu\equiv1\), Proposition~\ref{prop:wald} is an expectation form of the Benjamini--Schramm argument, \(\E_p|K_o|\ge(1-p)/(1-p(1+\Phi_V))\). Its consequence \(p_c(0)\le1/(\Phi_V+1)\) also follows from \cite[Theorem~2]{BS96} (see \cite[Theorem~6.46]{LP16}) and \(p_c^{\mathrm{bond}}\le p_c^{\mathrm{site}}\) \cite[Proposition~7.10]{LP16}, as \(p_c(0)\le p_c\).

(c) \emph{\(\theta=1\).} As \(X_{p,1}=X_{p,0}\) \cite[(3.1)]{Hut20}, and \(p_c(0)=p_c\) by sharpness of the phase transition \cite{AB87,DCT16}, \cite[Theorem~7.46]{LP16} (see \cite[\S1.3]{Hut20}), the case \(\theta=1\) gives \(p_c(G)\le1/(\Phw(G)+1)\): \eqref{eq:question} holds with \(p_c\) for \(\ph\). On \(\Trs\) this is weaker than \cite[Theorem~2]{BS96} with \cite[Proposition~7.10]{LP16}, as \(\Phw<\Phi_V=r+s-2\).
\end{remark}


{\small
\begin{thebibliography}{99}
\setlength{\itemsep}{1pt}

\bibitem{AB87}
M. Aizenman and D. J. Barsky.
\newblock Sharpness of the phase transition in percolation models.
\newblock \emph{Communications in Mathematical Physics}, 108(3):489--526, 1987.
\newblock \doi{10.1007/BF01212322}.

\bibitem{BLPS99}
I. Benjamini, R. Lyons, Y. Peres, and O. Schramm.
\newblock Group-invariant percolation on graphs.
\newblock \emph{Geometric and Functional Analysis}, 9(1):29--66, 1999.
\newblock \doi{10.1007/s000390050080}.

\bibitem{BS96}
I. Benjamini and O. Schramm.
\newblock Percolation beyond \(\mathbb Z^d\), many questions and a few answers.
\newblock \emph{Electronic Communications in Probability}, 1:71--82, 1996.
\newblock \doi{10.1214/ECP.v1-978}.

\bibitem{Big77}
J. D. Biggins.
\newblock Chernoff's theorem in the branching random walk.
\newblock \emph{Journal of Applied Probability}, 14(3):630--636, 1977.
\newblock \doi{10.2307/3213469}.

\bibitem{DCT16}
H. Duminil-Copin and V. Tassion.
\newblock A new proof of the sharpness of the phase transition for Bernoulli percolation and the Ising model.
\newblock \emph{Communications in Mathematical Physics}, 343(2):725--745, 2016.
\newblock \doi{10.1007/s00220-015-2480-z}.

\bibitem{HPS99}
O. H\"aggstr\"om, Y. Peres, and R. H. Schonmann.
\newblock Percolation on transitive graphs as a coalescent process: relentless merging followed by simultaneous uniqueness.
\newblock In \emph{Perplexing Problems in Probability}, volume~44 of \emph{Progress in Probability}, pages 69--90. Birkh\"auser, 1999.
\newblock \href{https://doi.org/10.1007/978-1-4612-2168-5_4}{doi:\,10.1007/978-1-4612-2168-5\_4}.

\bibitem{Ham61}
J. M. Hammersley.
\newblock Comparison of atom and bond percolation processes.
\newblock \emph{Journal of Mathematical Physics}, 2(5):728--733, 1961.
\newblock \doi{10.1063/1.1703764}.

\bibitem{Hut20}
T. Hutchcroft.
\newblock Nonuniqueness and mean-field criticality for percolation on nonunimodular transitive graphs.
\newblock \emph{Journal of the American Mathematical Society}, 33(4):1101--1165, 2020.
\newblock \doi{10.1090/jams/953}. \arxiv{1711.02590v3}.

\bibitem{LP16}
R. Lyons and Y. Peres.
\newblock \emph{Probability on Trees and Networks}.
\newblock Cambridge University Press, 2016.
\newblock \doi{10.1017/9781316672815}.

\bibitem{TT25}
G. Terlov and \'A. Tim\'ar.
\newblock Weighted-amenability and percolation.
\newblock \arxiv{2502.02560v2}, 2025.

\end{thebibliography}
}
\end{document}